\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Four coordinates for rational elements in a cyclotomic tower},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Four coordinates for rational elements in a cyclotomic tower}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give one polynomial with four auxiliary coordinates testing whether an arbitrary tuple in a localised real cyclotomic tower is rational.
Two-descent shows that every point on \(y^2=x^3-25x\) in the tower is rational.
We encode the tuple in a ratio of reciprocal abscissas and recover each entry by a height inequality uniform in the degree.
For finite sets of inverted primes, eliminating one coordinate from a five-variable representation gives a single eight-variable equation on the entire tower.
For suitable infinite sets of inverted primes a separate construction gives five variables and a prescribed projection count.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
represent computably enumerable sets by Diophantine
equations over the integers. The preprint of Sun and Xie
\cite{SX} gives a five-variable representation there.
Passing to a larger ring introduces the possibility of
solutions outside the rational field. This paper counts
how many auxiliary variables suffice to force a tuple of
arbitrary length back into that field.

Poonen and Shlapentokh~\cite{PS35} use elliptic curves of
rank one in the study of large subrings of number fields.
Shlapentokh~\cite{Shlap70} applies rank stability to rings
of algebraic numbers. Ray~\cite{Ray70} studies rank
constancy in cyclotomic extensions. We exploit a specific
two-descent and a comparison of heights at all conjugates.
This yields one formula even for the union of the fields'
rings of integers. We include the descent to isolate the
proof of the four-coordinate definition from any results
on the number of variables needed for undecidability.

Put \(L_\infty=\bigcup_{j\ge0}L_j\) where \(L_j=\Q(\zeta_{3^{j+1}}+\zeta_{3^{j+1}}^{-1})\). For a set of rational primes \(S\), write
\[
 R_S=\Z[S^{-1}],\qquad
 A_S=\bigcup_{j\ge0}\mathcal O_{L_j}[S^{-1}].
\]
We will use one equation over the whole union. We first give
a definition of the rational elements that also allows certain
infinite sets of denominators. The application to undecidability
will use finite \(S\).

\begin{theorem}\label{th:fields70}
For every \(a\ge1\) and \(m\ge1\) there is an effective polynomial
\(F_{a,m}\in\Z[\mathbf z,A,B,C,r]\), with \(m\) free arguments,
such that for every set \(S\) containing no prime
\(p\equiv1\bmod 2^{a+1}\), and every \(\mathbf z\in A_S^m\),
\[
 \mathbf z\in R_S^m
 \ \Longleftrightarrow\
 \exists A,B,C,r\in A_S\quad F_{a,m}(\mathbf z,A,B,C,r)=0.
\]
At such inputs one may take all four witnesses in \(R_S\).
At ordinary integer inputs they may be taken in \(\Z\).
In particular a single polynomial defines \(\Z^m\) throughout
the tower of integer rings, including the union and every
unital subring of it.
\end{theorem}

\begin{theorem}\label{th:eight70}
Fix any finite \(S\). For every computably enumerable set
\(\mathcal A\subseteq\mathbb N\) there is an effective
integer polynomial \(W(e,\mathbf y)\) with eight witnesses
such that, simultaneously for every unital subring \(R\subseteq A_S\)
and every \(e\in\mathbb N\),
\[
 e\in\mathcal A
 \quad\Longleftrightarrow\quad
 \exists\mathbf y\in R^8\quad W(e,\mathbf y)=0.
\]
Every positive input has an ordinary integer witness tuple.
\end{theorem}

The first theorem uses neither a comparison inequality nor
a small-variable representation of enumerable sets.
The second uses the five-variable theorem
of Section~315 of~\cite{Full56}. The allowed primes in the
first theorem can have density \(1-2^{-a}\) by the prime
number theorem in progressions. Neither theorem permits all
denominators. In particular the finite-level field assertion
of Theorem~380.4 of~\cite{Full56} is a different conclusion.

The two-coordinate map used in the proof has the following
form. We keep \(t\) nonzero and let \(v\) be the reciprocal
abscissa of a multiple of the same point.
\[
\begin{tikzcd}[column sep=large]
 P\arrow[r,"{[l]}"]\arrow[d,"T"']&{[l]P}\arrow[d,"T"]\\
 t\arrow[r,mapsto]&v
\end{tikzcd}
\qquad
 \frac{v}{t}\equiv
 (1+2z_1t+\cdots+2z_mt^m)^2\pmod {4t^{m+1}} .
\]
This congruence is local at primes where \(t\) has positive
order outside the allowed set. For \(m=1\), comparing a
conjugate cancels \(4t\) and forces \(t\) to divide
\(z_1-\sigma z_1\) there. The height argument below makes
this difference zero.

\section{A fixed group of elliptic points}
Put \(u_j=\zeta_{3^{j+1}}+\zeta_{3^{j+1}}^{-1}\)
for compatible primitive roots, \(L_j=\Q(u_j)\),
\(L_\infty=\bigcup_{j\ge0}L_j\). We have \(u_0=-1\).
We will use the curve \(E_5:y^2=x^3-25x\).
\subsection{Signs of units}

Write \(N:=3^j\). The group \(\operatorname{Gal}(L_j/\Q)\)
is cyclic of order \(N\), generated by the action of two on
roots of unity. Indeed two is primitive modulo nine, and the
order lifts at every subsequent step by
\(v_3(4^{3^a}-1)=a+1\). Thus two is inert in \(L_j\).
For \(j>0\) the three conjugates over the preceding
layer are the roots of
\[
                         T^3-3T-u_{j-1}.
\]
In particular each \(u_j\) is a unit.

Let \(g\) generate the Galois group. The conjugates of \(u_j\)
have independent sign vectors over \(\F_2\), recording negative
signs by ones. This holds at \(j=0\) since \(u_0=-1\).
For the induction put \(h=g^{N/3}\). The image of \(1+h+h^2\)
is the invariant subspace for \(h\), of dimension \(N/3\).
On the sign vector of \(u_j\) the projection is the sign of
the relative norm \(u_{j-1}\). Thus its orbit spans that image.
The kernel is irreducible as a module for \(g\), being killed
by \(1+T^{N/3}+T^{2N/3}\), irreducible of degree \(2N/3\)
over \(\F_2\) by the order of two modulo \(N\).
The vector has nonzero component there since the three real
roots over any preceding embedding sum to zero and cannot all
have the same sign. This proves the induction.

The conjugates of \(u_j\) are circular units since
\(\zeta+\zeta^{-1}=\zeta^{-1}(1-\zeta^4)/(1-\zeta^2)\).
By the sign calculation and the unit theorem they
generate the unit group modulo squares. Thus the circular
unit index is odd, and this index is the ordinary class
number of \(L_j\) by the prime-power conductor formula
\cite[Theorem~8.2]{Wash36}. Full signatures identify the
ordinary and narrow class groups.

Finally, if a unit \(a\) satisfies \(a\equiv b^2\bmod4\),
the element \((b+\sqrt a)/2\) satisfies an integral monic
quadratic of discriminant \(a\). A nonsquare \(a\) would
give an extension unramified at all finite places, excluded
by the narrow class number. The same argument applies to
a square congruence in the dyadic completion since there
is just one place over two and \(b\) can be lifted modulo
four.

\subsection{Two-descent}
Use full two-descent, with coordinates \(x,x-5\)
in \(L_j^\times/L_j^{\times2}\), and \(x+5\) their product.
For clarity the map on \(E_5(L_j)/2E_5(L_j)\) is injective.
For a root \(e\) the coordinate \(x-e\) has value one
at infinity and at \((e,0)\) has value
\(\prod_{e'\ne e}(e-e')\). The chord rule gives the
homomorphisms by evaluating the intersection polynomial
at \(e\), removing a factor \(X-e\) when necessary.
For the kernel, if \(s_i^2=x-e_i\) choose signs with
\(\prod s_i=-y\). A half has coordinates
\(x+\sum_{i<j}s_i s_j\) and
\(-y-(\sum_i s_i)\sum_{i<j}s_i s_j\), as follows by
substitution in the tangent rule. The formula includes
the case of one vanishing \(s_i\).

\begin{lemma}\label{lem:fivecurve70}
For \(E_5:y^2=x^3-25x\) one has
\(E_5(L_\infty)=E_5(\Q)\), and this group has rank one.
\end{lemma}
\begin{proof}
The prime five is inert in each \(L_j\), since
\(v_3(5^{2\cdot3^b}-1)=b+1\) by cubing.
Two is inert as well. The preceding calculation
gives odd narrow class number for \(L_j\), all unit signatures,
and the following two consequences. A totally positive unit is
a square, and any global unit that is a square modulo four at
the dyadic place is a square. For the latter assertion use the
same quadratic discriminant argument there, now over \(L_j\).

Use the two-descent above with roots
\(0,5,-5\). Translating by two-torsion makes the orders of
\(x,x-5\) at five both even, since the two order-parity
vectors of \((0,0),(5,0)\) are \((0,1),(1,0)\).
Apart from the identity the three factors are then nonzero.
Away from two and five they have even orders, by their
differences and the square product. At two the order of \(x\)
is even by the curve equation. Thus \(x\) has a global unit
class. Since \(x+5>0\) in every real embedding,
\((x-5)/x\) is totally positive. Up to squares it is
therefore \(1\) or \(2\), by odd class number and the unit
signatures. Its reduction at five is one, since the two even
orders force \(v_5(x)\le0\). Two stays nonsquare in the
odd degree residue extension. Hence the classes of \(x,x-5\)
agree and \(x+5=w^2\).

If \(v_2(x)<0\), removing the even power of two from \(x\)
gives a local unit square modulo four by \(x=w^2-5\).
The global unit class is trivial. If \(v_2(x)>0\), use
\(-(x-5)\equiv1\bmod4\) to get the class of \(-1\).
In applying the unit criterion, passing to a global unit
representative only changes the local unit by a square unit.

Suppose \(v_2(x)=0\). Both \(x+5,x-5\) have even order,
and they differ by ten, so both are units. Write \(x=t^2(x-5)\).
Then \(t,w\) are units with
\[
 w^2-5=t^2(w^2-10),\qquad tw\equiv w+1\pmod2 .
\]
Squaring the congruence gives \((tw)^2\equiv(w+1)^2\bmod4\).
Substitution shows \(t^2\equiv w+1\bmod2\).
Consequently \(\bar w^2=\bar w+1\), since
\(\bar w+1=\overline{tw}\ne0\). This is impossible in the
residue field of odd degree over \(\mathbb F_2\).

There are at most two normalised pairs, hence at most
eight classes before translation, giving rank at most one.
The point \((25/4,75/8)\) has infinite order by the
Nagell--Lutz theorem~\cite{AEC}. A point of order three would have
\(3x^4-150x^2-625=0\) by duplication, hence
\(x^2=25\pm50\sqrt3/3\), impossible in odd degree.
At three the curve has good reduction and the extension
is totally ramified. Every difference between a prime-to-three
torsion point and its conjugate therefore reduces to the
identity. Reduction is injective on this torsion, so each
such point is rational. The rank over \(\Q\) equals the rank over \(L_j\), so the differences of conjugates
of a point with that point are rational torsion and give a
homomorphism from a three-group. It vanishes.
\end{proof}

\section{Prescribing a ratio of reciprocal abscissas}

Write \(T(P)=1/x(P)\) and \(f(t)=t-25t^3\). For \(t\ne0\)
the condition that \(f(t)\) be a square is equivalent to
\(t=T(P)\) for an affine point, since \(f(t)=(t^2y(P))^2\).

\begin{lemma}\label{lem:lift70}
Given a positive integer \(M\), there is a nontorsion
\(P\in E_5(\Q)\) with \(t=T(P)=b_0/a_0\) in lowest terms,
\(M\mid b_0\) and \(16\mid b_0\). For any integer polynomial
\(K(T)\) with \(K(0)=1\) and any \(h\ge1\) one can then
choose an integer \(l>0\) with
\[
       \frac{T([l]P)/t-K(t)^2}{t^h}
          \quad\text{integral at every prime of } b_0 .
\]
\end{lemma}
\begin{proof}
Take a sufficiently divisible multiple of the displayed point
of infinite order. At each prime of \(2M\), an arbitrarily
small formal neighbourhood of the identity is an open subgroup
of finite index by compactness. Use their common multiple.

At a prime dividing \(b_0\) the point is in the formal group
with parameter \(z=-x/y\), since \(x\) has a pole.
Here \(z^2=t/(1-25t^2)\) and \(t\) is an integral power
series in \(z^2\) with initial term \(z^2\).
In particular \(v_p(t)=2v_p(z)\), with \(v_2(z)\ge2\).
For \(l\equiv1\bmod p\) at odd \(p\), or \(l\equiv1\bmod4\)
at two, write \(z_l\) for the parameter of \([l]P\).
If \(j\ge1\) at odd \(p\), or \(j\ge2\) at two, and
\(p\nmid u\), then
\[
 v_p(z_{l+p^ju}-z_l)=v_p(z)+j,\qquad
 v_p\left(\frac{T([l+p^ju]P)-T([l]P)}{t}\right)
      =j+v_p(2).
\]
Indeed the integral formal addition series has linear terms
\(X+Y\) and all higher terms divisible by \(XY\).
The multiplication series for \(p\) is odd in this parameter
and starts with \(pZ\), so it raises the positive order by
exactly one. Multiplication by a unit preserves the order.
These facts prove the first equality. For the second use
the difference of the two squared parameters times a unit.
Their sum has order \(v_p(z)+v_p(2)\).

Start with \(l=1\). The target \(K(t)^2\) agrees with one
modulo \(p\) at odd primes and modulo eight at two.
The equalities show that the \(p\) possible next digits of \(l\)
give distinct next digits of the ratio. Lift to precision
\(h v_p(t)\) at each prime and combine the resulting classes
by the Chinese remainder theorem.
\end{proof}

\subsection{The four coordinates}

Work in a finite \(L=L_j\) containing all entries of a proposed
solution, and put \(A_{S,L}=\mathcal O_L[S^{-1}]\). Write
\(h_0\) for absolute logarithmic Weil height. For nonzero \(M\)
in this ring put
\[
  \mu_S(M)=\frac1{[L:\Q]}\sum_{\mathfrak p\nmid S}
           v_{\mathfrak p}(M)\log\mathrm N\mathfrak p ,
\]
using discrete orders at finite primes not over \(S\).
Choose a prime \(q>2^{m+2}\) congruent to one modulo \(2^{a+1}\).
For \(\mathbf z\in A_{S,L}^m\) one may take
\[
             M=\left(q\prod_i(1+z_i^{2^a})\right)^2 .
\]
It is nonzero, divisible by \(q\), and
\begin{equation}\label{eq:size70}
       \mu_S(M)>\log 2+2\max_i h_0(z_i).
\end{equation}
Indeed, by the product formula \(\mu_S\) is the sum of the
normalised logarithms at infinity and over \(S\). At infinity
\(1+z_i^{2^a}\) dominates \(\max(1,|z_i|)^{2^a}\).
At odd \(p\in S\) the same equality of absolute values
holds with the maximum, since the residue degree is odd
and \(2^{a+1}\nmid p-1\), so no residue unit has
\(2^a\)-th power \(-1\). At two there can be a loss of
\(\log 2\) per factor. Indeed a unit giving zero modulo two
reduces to one, and its square is one modulo four since two
is unramified. The choice of \(q\) covers this loss.

The construction works with any such \(M\) satisfying
\eqref{eq:size70} and divisible by \(q\). Let \(d\ne0\)
be a rational integer dividing \(M\), and \(w\in A_{S,L}\). We also
test \(w/d\in A_{S,L}\). For the first theorem take
\(d=1,\ w=0\). Choose relatively prime integers
\(c_1,c_2>1\), both coprime to \(d\), each with a prime
factor outside \(S\), and put \(G(X)=(1+c_1X)(1+c_2X)\).
For the first theorem take two distinct primes congruent to
one modulo \(2^{a+1}\). In the other application \(S\) is finite.
Using three coordinates \(A,B,C\), put
\[
 a_1=1+MA,\qquad b_1=MB,\qquad e_1=1+b_1,\qquad
 t=b_1/a_1,\qquad K(T)=1+2\sum_{i=1}^m z_iT^i ,
\]
\[
 v=t\left(K(t)^2+4t^{m+1}C/e_1\right),\qquad
 D_0=a_1^{2m+3} e_1,\qquad
 U=D_0^4 f(t),\qquad V=4D_0^4 f(v).
\]
In particular \(a_1,e_1\ne0\) by reduction at \(q\).
The expressions \(U,V\) are integral polynomials in the data.
For a fourth coordinate \(r\) and a possible translation \(\mathcal L w\)
put
\[
 S_0=d^2 B,\quad T_0=d^2 a_1 G(A+w/d),\qquad
 Z_0=S_0(r-\mathcal L w)-T_0.
\]
Our equation is
\begin{equation}\label{eq:cert70}
 Z_0^4-2(U+V)S_0^2 Z_0^2+(U-V)^2 S_0^4=0.
\end{equation}
For now \(\mathcal L\) can be any element of \(A_{S,L}\).

If \(B=0\) this equation would give
\(dA+w=-d/c_i\), impossible at a prime of \(c_i\)
outside \(S\). Thus \(t\ne0\). Modulo a prime over \(q\),
\(t\) vanishes and \(v/t\) reduces to one. It follows
that \(v\ne0\) and \(V/U\) reduces to four, so
\(U\ne V\) and \(UV\ne0\). Write \(u=Z_0/S_0\).
It is a nonzero root of a monic integral quartic over
\(A_{S,L}\), hence belongs to this ring. In particular
\(T_0/S_0\in A_{S,L}\). In the application with \(d\ne1\)
we require \(d\mid M\). At every prime outside \(S\) dividing
\(d\) the element \(a_1\) is then a unit. A pole of \(w/d\)
would give poles in both factors of \(G(A+w/d)\), contradicting
integrality of \(a_1G(A+w/d)/B\). Thus \(w/d\in A_{S,L}\).

The quartic gives
\[
 \left(\frac{u+(U-V)/u}{2}\right)^2=U,\qquad
 \left(\frac{u-(U-V)/u}{2}\right)^2=V.
\]
Lemma~\ref{lem:fivecurve70} now forces \(t,v\in\Q\).
At every prime outside \(S\) with \(v_{\mathfrak p}(t)>0\),
the element \(b_1\) has positive order and \(e_1\) is a unit.
Consequently \(v/t\equiv K(t)^2\bmod 4t^{m+1}\) locally.
The same assertion holds after replacing each \(z_i\) by
\(\sigma z_i\) for any \(\sigma\in\operatorname{Gal}(L/\Q)\).
Indeed all primes over the same rational prime have positive
order on \(t\). The sum \(K(t)+K^\sigma(t)\)
is twice a unit at every
prime under consideration. Cancelling the two factors of two
in the difference of squares gives
\[
             \sum_i(z_i-\sigma z_i)t^{i-1}
                         \equiv0\bmod t^m.
\]
Every prime contributing to \(\mu_S(M)\) has
\(v_{\mathfrak p}(t)\ge v_{\mathfrak p}(M)\).
If \(z_1-\sigma z_1\ne0\), its height is therefore at least
\(\mu_S(M)\), contrary to~\eqref{eq:size70}. Divide the
congruence by \(t\) after this equality and repeat.
This proves \(\mathbf z\in R_S^m\).

For the converse take \(\mathbf z\in R_S^m\) and nonzero
\(M\in R_S\) as above, with \(w/d,\mathcal L w\in R_S\).
Work first over \(R_S\). Choose \(t=b_0/a_0\) by
Lemma~\ref{lem:lift70}, requiring \(b_0\) divisible by
the numerator of \(M\). Choose \(v=T([l]P)\) so that
\[
                    R_0=\frac{v/t-K(t)^2}{4t^{m+1}}
\]
is integral at every prime of \(b_0\) outside \(S\).
The proof of that lemma works with coefficients in \(R_S\)
by lifting only at these primes, using \(h=m+2\) to
allow for four since \(16\mid b_0\).

Take \(a_1=s a_0,\ b_1=s b_0\) for an integer \(s\ne0\).
At the primes of \(b_0\) outside \(S\) first choose
\(A_0\in R_S\) so that \(G(A_0+w/d)\equiv0\bmod b_0\),
using the factor with unit leading coefficient at each prime.
Require
\[
          s a_0\equiv1+M A_0\bmod M b_0 .
\]
This is possible since \(a_0\) is a unit at the indicated primes.
At the remaining primes outside \(S\) where \(R_0\) has a pole,
require \(1+s b_0\) to cancel that pole. The Chinese remainder
theorem meets both lists. Then
\[
       A=(s a_0-1)/M,\qquad B=s b_0/M,\qquad
       C=(1+s b_0)R_0
\]
belong to \(R_S\), and \(G(A+w/d)\) is divisible by \(b_0\).
In \(a_1G(A+w/d)/B\) the scale \(s\) cancels, leaving an
element of \(R_S\). Both \(U,V\) have rational square roots,
necessarily in \(R_S\). Their sum plus \(T_0/S_0+\mathcal L w\)
gives \(r\). If the original data are integral, the same
construction may be performed over \(\Z\) at all primes.
With \(\mathcal L=w=0,\ d=1\), this completes the proof of
Theorem~\ref{th:fields70}.

\subsection{Combining the last coordinate with the square roots}

\begin{proof}[Proof of Theorem~\ref{th:eight70}]
Choose \(a\ge1\) large enough for the given finite \(S\).
Apply Theorem~315.3 of~\cite{Full56} to the padded set of pairs
\((e,j)\) with \(e\in\mathcal A,\ j\ge0\), coded by
\((e+j)^2+e\). The coding is injective by the intervals
between consecutive squares. If necessary multiply the supplied
polynomial by one plus the square of a witness to ensure
positive degree in the five witnesses. A unimodular change
of these coordinates puts the polynomial in the form
\[
       d t_0^n+\sum_{i<n}p_i(e,\mathbf u)t_0^i,\qquad
          \mathbf u=(u_1,u_2,u_3,u_4),
\]
where the leading coefficient \(d\) is nonzero and depends
only on \(e\). Indeed choose a primitive integral direction
off the leading form before specialising the coded parameter.
Then fix \(j\) large enough to put every code above the
integer roots of the resulting leading coefficient.
For \(w=d t_0\) use the monic equation
\[
              P(w)=w^n+\sum_{i<n} d^{n-1-i}p_i(e,\mathbf u)w^i=0.
\]

Apply the certificate~\eqref{eq:cert70} to
\(\mathbf z=(\mathbf u,w)\) with
\[
 M=\left(qd(1+e^{2^a})\prod_i(1+u_i^{2^a})\right)^b.
\]
Choose \(b\) effectively so that~\eqref{eq:size70} holds
whenever \(w\in A_{S,L}\) is a root of \(P\).
Indeed \(h_0(w)\le c(1+h_0(e)+\sum_i h_0(u_i))\)
by the monic root bound, and the estimate for \(\mu_S\)
above gives a fixed positive multiple of this last parenthesis
before raising to \(b\). The factor \(d\) has nonnegative
contribution since it is an integer. The two constants in \(G\)
may be chosen polynomially in \(d\), for example
\[
        c_1=1+(P_S d)^2,\qquad c_2=1+(P_S d c_1)^2,
               \qquad P_S=\prod_{p\in S}p .
\]
They are prime to \(dP_S\) and to each other.

We eliminate \(w\) by the resultant of \(P\) and the left
side of~\eqref{eq:cert70}, taken in \(w\). The eight remaining
variables are \(\mathbf u,A,B,C,r\). Monicity makes this
resultant the product over all roots, including multiplicities,
at every specialisation. We specify the translation \(\mathcal L\)
to ensure that a common root belongs to the given layer.

Write \(\mathbf x=(e,\mathbf u,A,B,C)\), of length \(s\),
and let \(H\) denote the absolute logarithmic projective
height of \([1:\mathbf x]\). Take a power of two \(h>s\),
and an integer \(J>4P_S^{2s}\) coprime to \(P_S\).
Set
\[
                 \mathcal L=\left(J+\sum_{i=1}^s P_S^i x_i^h\right)^k.
\]
For \(\mathbf x\) in \(A_{S,L}\) we have
\(h_0(\mathcal L)\ge k(\log2+H)\).
In fact the inner sum including \(J\) dominates
\(J^{1/2}\max(1,\|\mathbf x\|_\infty)^{h/2}\) at each
real embedding. At a place over \(p\in S\) the nonzero
terms have distinct orders modulo \(h\) because the
ramification index \(e_{\mathfrak p}\) is odd. Indeed the
constant \(J\) has order zero, and the other orders reduce
to \(i e_{\mathfrak p}\bmod h\), with \(1\le i\le s<h\).
Thus the least order occurs only once. With \(|p|_p=p^{-1}\) its
absolute value is at least
\(p^{-s}\max(1,\|\mathbf x\|_p)^h\).
Summing the normalised logarithms proves the bound.

At any common root \(w\), even before proving \(w\in L\),
monicity gives integrality outside \(S\) in its own field.
Thus \(B=0\) is impossible by the same argument as above
since \(M\) is independent of \(w\).
The quartic gives
\[
                r-\mathcal L w=T_0/S_0+\epsilon\sqrt U+\epsilon'\sqrt V
                       \quad(\epsilon,\epsilon'\in\{1,-1\}).
\]
The right side and \(w\) have heights bounded by \(c'(1+H)\)
with \(c'\) effective and independent of \(k,r\) and
the layer, where the padding index has already been fixed.
Indeed one first bounds the monic root and then uses the
usual sum, product and quotient inequalities for height.
If \(w'\ne w\) were conjugate over \(L\), subtracting
the two equalities and dividing by \(w'-w\) would give
\(h_0(\mathcal L)\le 4c'(1+H)+2\log2\).
Choose \(k\) so this is impossible.

Now \(w\in A_{S,L}\). The certificate proves
\(\mathbf u,w\in R_S\) and \(w/d\in R_S\), the latter by
intersection with \(\Q\). Undoing the change of variables
gives the original five witnesses in \(R_S\), as required.
In the forward direction the five witnesses can be taken
in \(\Z\), so the integral construction of the certificate
gives a zero of the resultant in \(\Z^8\). Every finite
tuple over the union belongs to some finite layer, proving
the simultaneous assertion.
\end{proof}

\subsection{Five variables with a sparse set of denominators}

\begin{corollary}\label{cor:five70}
There is an explicit integer polynomial \(J(m,Z,A,B,C,r)\)
with the following property. For \emph{every} subset \(T\) of
the primes greater than three that are three modulo eight,
and every ring \(R_T\subseteq R\subseteq A_T\), the projection
of \(J=0\) in \(R^5\) to \(Z\), at \(m\in\Z\), is
\[
         \{Z\in R_T:(3Z+1)(3Z+1-m)\in R_T^\times\}.
\]
Consequently one can choose a recursive, arbitrarily sparse
infinite \(T\) as in Theorem~200.1 of~\cite{Full56} such that
solvability of this family in five variables is undecidable
simultaneously over all these rings. More generally the numbers
of distinct \(Z\)-values realise the output counts of that
theorem, including its oracle version.
\end{corollary}
\begin{proof}
Put \(d=(3Z+1)(3Z+1-m)\). Use the certificate with the single
digit \(Z\), \(a=1\), \(q=13\), \(M=(13d(1+Z^2))^2\)
and no translation. Replace \(S_0,T_0\) by
\[
 S_0=d^4 B,\qquad
 T_0=a_1\prod_{c\in\{7,23\}}\big(1+d^2(1+c A)\big).
\]
This defines \(J\) by~\eqref{eq:cert70}. If \(d=0\) then
\(S_0=0,\ T_0=1\). Otherwise the factors in \(T_0\) cannot
vanish. At a prime over \(c\), which is not inverted, the
corresponding factor reduces to \(1+d^2\), nonzero since
the residue degree is odd and \(c\equiv3\bmod4\).
Thus \(B\ne0\). At every prime outside \(T\) dividing \(d\)
the numerator \(T_0\) is a unit, contradicting integrality
of \(T_0/S_0\). Hence \(d\) is a unit. Its contribution to
\(\mu_T(M)\) is zero and the certificate forces \(Z\in R_T\).
Conversely when \(Z\in R_T\) and \(d\) is a unit the lifting
argument is unchanged. At each prime of \(b_0\) outside \(T\)
one of the two new linear factors in \(A\) has unit slope
and can be set to zero modulo the required prime power.

Now take \(m=24\cdot2^{N(i,e)}\) as in
Theorem~200.1 of~\cite{Full56} and use its conclusion over \(\Q\).
The missing coordinate of the cubic is uniquely \(1/d\).
For the undecidability assertion take the empty oracle and
a program printing a single output precisely on a chosen
nonrecursive computably enumerable set. This choice uses the
exponential sequence and needs no bound from~\cite[(523)]{Full56}.
The count here concerns the projection, with no restriction
on multiplicities of its fibres.
\end{proof}

The script \path{checks/check_fields70.py} checks the dyadic
residue obstruction in small layers, the formal lifting on a
rational point, and an integral instance of the certificate.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}